\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{links}{RGB}{22,59,109}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Lower tails of the spin-glass susceptibility in the Edwards–Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin-glass susceptibility, replica overlap, sample-to-sample fluctuations, Gaussian disorder, inverse Ising problem}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\Jav}[1]{\langle #1\rangle_J}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\HS}{\mathrm{HS}}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\versionline}{\small Version 1 \quad \href{https://doi.org/10.5281/zenodo.25891643}{doi.org/10.5281/zenodo.25891643}}
\allowdisplaybreaks[1]
\title{Lower tails of the spin-glass susceptibility\\in the Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\\
\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad
\href{https://orcid.org/0000-0002-6999-3691}{ORCID 0000-0002-6999-3691}}
\date{January 2027\\[3pt]\versionline}

\begin{document}
\maketitle

\begin{abstract}
How likely is a realization of the couplings for which two equilibrium replicas have small mean squared overlap?
We consider the zero-field Edwards--Anderson model on a periodic box of side \(L\) in fixed dimension \(d\), with \(N=L^d\) sites, independent standard Gaussian bonds and fixed inverse temperature \(\beta>0\).
Write \(\chi\) for \(N\) times the thermal mean squared overlap at fixed disorder.
For \(2\le s\le N\) we prove that the probability of \(\chi\le s\) is at least \(\exp(-C N s^{-1/d})\), with \(C\) depending only on \(d\) and \(\beta\).
At a fixed fraction of \(N\) the exponent in this lower bound is of surface order.
The bound holds even after fixing the bonds inside a suitable partition into boxes.
We obtain it by changing the crossing bonds collectively, using the gradient of the log partition function.
As \(s\) decreases to the minimum value \(1\), we give a separate asymptotic formula for the logarithm of the probability, uniform over bounded-degree graphs with a positive density of edges.
\end{abstract}

\section{Two averages and two scales}

A single pair of spin configurations can have small overlap by chance.
Here we ask how often the couplings themselves make the mean squared overlap small.
For example, if the zero-field system splits into \(k\) independent pieces of equal size, the products of the two replica spins at one representative site per piece are independent fair signs.
Even if the spins inside each piece are perfectly locked together, the mean squared overlap of the whole system is then only \(1/k\).
Our first result quantifies how much it costs to achieve a comparable reduction on a lattice with every nearest-neighbor bond present.

Let \(G=(V,E)\) be a finite simple graph with \(N=|V|\). The zero-field Ising law on \(\{-1,1\}^V\) is
\[
 \mu_J(\sigma)=Z(J)^{-1}
 \exp\left(\beta\sum_{\{i,j\}\in E}J_{ij}\sigma_i\sigma_j\right),
 \qquad 0<\beta<\infty .
\]
Edges are counted once. We write \(\Jav{\cdot}\) for expectation at fixed \(J\), using as many independent replicas as the integrand requires.
For two replicas \(\sigma,\tau\) let \(R=N^{-1}\sum_i\sigma_i\tau_i\).
The sample spin-glass susceptibility is
\begin{equation}\label{eq:chi}
 \chi(J)=N\Jav{R^2}=\frac1N\sum_{i,j\in V} c_{ij}^2,
 \qquad c_{ij}=\Jav{\sigma_i\sigma_j}.
\end{equation}
The last sum is over ordered pairs. Its diagonal contributes exactly one.
All probabilities in the main results are over the couplings.

\begin{theorem}[A bound uniform in the threshold]\label{th:surface}
On the nearest-neighbor torus \((\Z/L\Z)^d\), \(L\ge3\), \(d\ge1\), with independent standard Gaussian bonds, there is \(C=C(d,\beta)<\infty\) such that for \(2\le s\le N=L^d\),
\begin{equation}\label{eq:surface}
 \Prob\{\chi(J)\le s\}\ \ge\ \exp\bigl(-C N s^{-1/d}\bigr).
\end{equation}
For each \(L,s\) there is a deterministic partition into boxes such that the bound holds for every choice of the internal bonds, with only the crossing bonds random.
The same conclusions hold for independent bonds of common law \(\pi\), with \(C\) also depending on \(\pi\), if \(\pi\) has an atom at zero or if its absolutely continuous part has density \(p\) satisfying
\begin{equation}\label{eq:density}
 \int_{-a}^{a} p(u)^{-\alpha}\,du<\infty
 \quad\text{for some }a,\alpha>0 .
\end{equation}
\end{theorem}

In particular, put \(s=qN\) for a fixed \(0<q<1\).
The Gaussian Edwards--Anderson model \cite{EA} satisfies, for all sufficiently large \(L\),
\begin{equation}\label{eq:fixed}
 -\log\Prob\{\Jav{R^2}\le q\}\le C q^{-1/d} L^{d-1}.
\end{equation}
The surface area enters because one can separate a fixed number of macroscopic boxes using that many bonds.
A direct attempt to make every one of \(m\) crossing bonds smaller than \(1/m\) would cost order \(m\log m\) in the negative log probability for Gaussian disorder.
We instead control their collective effect on the spin correlations.
The estimate is one-sided. In particular it allows the probability in \eqref{eq:fixed} to tend to one.

Near the minimum, the diagonal in \eqref{eq:chi} leaves a budget of only \(\delta N\) for all the squared off-diagonal correlations when \(\chi\le1+\delta\).
This forces almost all bonds to be weak, even when their signs can cause cancellations.
Write \(v_m=\pi^{m/2}/\Gamma(1+m/2)\) for the volume of the unit Euclidean ball in \(\R^m\).

\begin{theorem}[Near the minimum]\label{th:floor}
Fix \(D<\infty\), \(\kappa>0\) and \(\beta>0\).
Let \(G\) have maximum degree at most \(D\) and \(m=|E|\ge\kappa N\).
Assume that all the bonds are independent with a common law whose restriction to a neighborhood of zero is absolutely continuous with continuous density \(f\), where \(f(0)>0\).
As \(\delta\downarrow0\),
\begin{equation}\label{eq:floor}
 \log\Prob\{\chi(J)\le1+\delta\}
   =\log\left[f(0)^m v_m
          \left(\frac{\delta N}{2\beta^2}\right)^{m/2}\right]+o(N).
\end{equation}
The error divided by \(N\) tends to zero uniformly over the graphs, including their sizes. For standard Gaussian bonds the error is \(O_{D,\kappa,\beta}(N\delta^{1/4})\).
\end{theorem}

For Gaussian bonds on the torus, \(m=dN\), so the leading expression inside the logarithm becomes
\[
 \frac{1}{\Gamma(1+dN/2)}
       \left(\frac{\delta N}{4\beta^2}\right)^{dN/2}.
\]
The constant \(2\) in the denominator of \eqref{eq:floor} comes from counting both orientations of each edge.
Indeed, to first order at \(J=0\), \(c_{ij}=\beta J_{ij}\) on edges and the other off-diagonal correlations vanish to first order.
The formula is what one obtains by integrating the density at zero over the ball suggested by this linearization.
The issue is uniformity. For large \(N\) the radius of that ball can be large even for very small \(\delta\).

\subsection*{Relation to earlier work}

The Janus Collaboration \cite{Janus} studied sample-to-sample fluctuations of the overlap distribution in three dimensions, including the distribution over samples of the thermal mass of a central overlap interval.
The distinction between this mass and \eqref{eq:chi} matters.
A sample may place substantial mass near zero and still have a large second moment if it also gives weight to large overlaps.
Our estimates concern the event that the entire second moment is small.
At sufficiently high temperature a size-independent bound on \(\E\chi\), as follows for instance from \cite[Theorem~1]{Decay}, already implies \(\Prob\{\chi\le qN\}\to1\) for fixed \(q>0\) by Markov's inequality. Theorem~\ref{th:surface} works at every fixed positive temperature and allows arbitrary internal bonds.

The two proofs use different features of the Gibbs law.
In Sections~\ref{sec:cut} and~\ref{sec:nested} the Hessian of the log partition function detects the combinations of crossing bonds to which the system is most sensitive. An inverse map reduces the effect of those combinations.
In Section~\ref{sec:floor} we work directly with the conditional law of one spin.
The resulting local estimate avoids imposing a uniform small-coupling assumption in the upper bound.

\section{Controlling correlations across a partition}\label{sec:cut}

Partition the sites into nonempty blocks \(\mathcal B\), and put
\[
 b=\sum_{B\in\mathcal B}\left(\frac{|B|}{N}\right)^2,\qquad
 A=\frac1{N^2}\sum_{\substack{i,j\in V\\\text{in different blocks}}} c_{ij}^2 .
\]
The contribution of within-block pairs gives the deterministic bound
\(\chi/N\le b+A\).
Throughout this section the internal bonds are arbitrary fixed real numbers. Let \(m\) count the edges between distinct blocks.

\begin{proposition}[One partition]\label{prop:cut}
If the crossing bonds are independent standard Gaussians, then for every \(t,r>0\),
\begin{equation}\label{eq:cut}
 \Prob\{A\le r\}\ge
 \left(1-\frac{1-b}{4tr}\right)_+ (1+t\beta^2)^{-m},
 \qquad x_+=\max(x,0).
\end{equation}
\end{proposition}

For example, divide a periodic box of even side \(L\ge4\) into two equal slabs. Then \(b=1/2\) and \(m=2L^{d-1}\). Taking \(r=1/4\) and \(t=1\) shows that \(\Jav{R^2}\le3/4\) with probability at least \(\tfrac12(1+\beta^2)^{-2L^{d-1}}\), whatever the internal bonds.
The same argument works for many blocks, but choosing \(t\) of order \(N/s\) for all the cuts at once introduces a logarithmic loss as \(s/N\) decreases. Section~\ref{sec:nested} removes it.

\subsection{Changing the crossing bonds}

Write \(j\in\R^m\) for the crossing bonds, \(X(\sigma)\) for the vector of spin products on those edges and \(F(j)=\log Z(j)\). A subscript \(j\) keeps the internal bonds implicit. Differentiation of a finite sum gives
\[
 \nabla F(j)=\beta\av{X}_j,\qquad
 \nabla^2 F(j)=\beta^2 C_j,\qquad C_j=\Cov_j(X,X).
\]
The mean of each coordinate of \(X\) is zero when \(j=0\), since one may flip the spins of either adjacent block. Thus \(F\) is convex and minimized at zero. For \(t>0\) consider
\begin{equation}\label{eq:map}
 y=T(j)=j+t\nabla F(j),\qquad
 j=T^{-1}(y)=\mathop{\rm arg\,min}_{z\in\R^m}
 \left\{\tfrac12\norm{z-y}^2+tF(z)\right\}.
\end{equation}
The second expression is the proximal map of \(tF\) in the usual convex-analytic terminology \cite[Sec.~1.1]{PB}. The minimum exists by coercivity and is unique by strict convexity. The Jacobian \(I+t\beta^2 C_j\) is positive definite, so the inverse is smooth.

Let \(Y\) be a standard Gaussian vector with law \(\gamma\), and let \(\nu\) be the law of \(T^{-1}(Y)\).
We will make \(A\) small under \(\nu\) and transfer the event back to \(\gamma\).
Since \(j\cdot\nabla F(j)\ge0\), we have \(\norm{T(j)}\ge\norm j\).
Each diagonal entry of \(C_j\) is at most one. By change of variables and Hadamard's determinant bound,
\begin{equation}\label{eq:jac}
 \frac{d\nu}{d\gamma}(j)=
 e^{(\norm j^2-\norm{T(j)}^2)/2}\det(I+t\beta^2 C_j)
 \le (1+t\beta^2)^m .
\end{equation}
This is the probability cost of the map. We next calculate its effect on the correlations.

\subsection{Sensitivity in the new variables}

If \(W(\sigma)\) is any finite vector of real observables, let
\(M(y)=\av{W}_{T^{-1}(y)}\).
A related covariance estimate appears in \cite[proof of Lemma~2]{Prediction} for the posterior distribution of the bonds given observed replicas. Here the inverse Jacobian enters twice when we square the derivative.
The following estimate has no dimension factor. We use the Hilbert--Schmidt norm, the square root of the sum of the squared matrix entries.

\begin{lemma}\label{lem:gradient}
For \(j=T^{-1}(y)\),
\begin{equation}\label{eq:grad}
 \norm{\nabla M(y)}_{\HS}^2
 \le \frac{\tr\Cov_j(W,W)}{4t}.
\end{equation}
\end{lemma}
\begin{proof}
Write \(B=\Cov_j(W,X)\), \(C=C_j\). The chain rule gives
\[
 \nabla M(y)=\beta B(I+t\beta^2 C)^{-1}.
\]
Take an orthonormal eigenbasis \(e_\ell\) of \(C\), with eigenvalues \(\lambda_\ell\).
When \(\lambda_\ell=0\), the thermal fluctuation of \(e_\ell\cdot X\) vanishes, so \(Be_\ell=0\).
For the remaining indices,
\[
 \frac{e_\ell\cdot(X-\av{X}_j)}{\sqrt{\lambda_\ell}}
\]
form an orthonormal system in \(L^2(\mu_j)\).
Applying Bessel's inequality to each centered component of \(W\) and summing yields
\[
 \sum_{\lambda_\ell>0}\frac{\norm{Be_\ell}^2}{\lambda_\ell}
 \le \tr\Cov_j(W,W).
\]
It follows that
\[
 \norm{\nabla M(y)}_{\HS}^2
 =\sum_{\lambda_\ell>0}
 \frac{\beta^2\lambda_\ell}{(1+t\beta^2\lambda_\ell)^2}
 \frac{\norm{Be_\ell}^2}{\lambda_\ell}.
\]
The first factor is at most \(1/(4t)\) by \((1+u)^2\ge4u\) for \(u\ge0\).
\end{proof}

A large eigenvalue means that a small change in a linear combination of bonds can have a large effect on the Gibbs law.
The derivative of the inverse map in \eqref{eq:map} reduces that change by the factor \((1+t\beta^2\lambda_\ell)^{-1}\).
This is why a bound on the sensitivity of all the observables together is possible.

\subsection{Why the mean vanishes}

\begin{proof}[Proof of Proposition~\ref{prop:cut}]
Take the vector \(W\) with components \(\sigma_i\sigma_j/N\) over ordered pairs in different blocks. Then \(\norm{M(y)}^2=A\) at \(j=T^{-1}(y)\), and \(\tr\Cov_j(W,W)\le1-b\).

Choose one block, reverse all its spins and let \(S\) reverse the signs of all bonds leaving that block.
This simultaneous change preserves the energy. In particular, \(F(Sj)=F(j)\), so \(T(Sj)=ST(j)\) and the same equivariance holds for the inverse.
Given a pair in different blocks, choose the block containing its first site. The corresponding component of \(M\) changes sign under \(y\mapsto Sy\).
Since \(SY\) has the same law as \(Y\), we obtain \(\E M(Y)=0\).

For clarity, the Gaussian Poincar\'e inequality used here follows by taking an independent copy \(Y'\) and setting \(Y_u=uY+\sqrt{1-u^2}\,Y'\).
For \(0<u<1\), differentiation and Gaussian integration by parts in \(Y,Y'\) give
\[
 \frac{d}{du}\E[M(Y)\cdot M(Y_u)]
 =\E\sum_{i,k}\partial_k M_i(Y)\,\partial_k M_i(Y_u).
\]
The terms containing second derivatives cancel. The functions here have bounded first and second derivatives, by finiteness of the spin space and the bound of one on the operator norm of the inverse Jacobian.
Integrating from zero to one and applying Cauchy--Schwarz gives
\[
 \E\norm{M(Y)-\E M(Y)}^2\le \E\norm{\nabla M(Y)}_{\HS}^2 .
\]
Thus \(\E_\nu A\le(1-b)/(4t)\) by Lemma~\ref{lem:gradient}.
Markov's inequality and \eqref{eq:jac} prove the proposition.
\end{proof}

\section{Separating pairs at successive scales}\label{sec:nested}

To make \(\chi\le s\), we aim for final boxes of volume at most \(s/2\). It then suffices to bound the contribution from pairs in different final boxes to \(\chi/N\) by \(s/(2N)\).
The key observation is that the first few cuts separate many pairs but contain few bonds.
We can afford very narrow input intervals for those bonds. Subsequent cuts contain more bonds, but fewer pairs still need to be separated.

\begin{proof}[Proof of Theorem~\ref{th:surface}]
Put \(q=s/N\). Start with one box at level zero. At each step bisect each coordinate interval into consecutive intervals whose lengths differ by at most one, retaining singletons. Use the same splits across the grid and take Cartesian products. Stop at level
\[
 S=\min\left\{\lceil\log_2 L\rceil,\,
        \left\lceil\log_2\bigl(2(2/q)^{1/d}\bigr)\right\rceil\right\}.
\]
Write \(b_\ell\) for the fraction of ordered pairs in the same box at level \(\ell\), and \(E_\ell\) for the edges first separated at that level, of cardinality \(m_\ell\).
As each side length is at most \(\lceil L/2^\ell\rceil\), the largest volume fraction bounds \(b_\ell\) by \(2^{d(1-\ell)}\) through level \(S\).
There are at most \(2^\ell\) boundary planes in each direction, including the periodic seam. Hence
\begin{equation}\label{eq:counts}
 m_\ell\le d\,2^\ell L^{d-1},\qquad
 b_S\le q/2,\qquad 2^{-dS}\le q/2 .
\end{equation}
If the first stopping rule applies, use \(b_S=1/N\le q/2\).
Fix all bonds internal to the final boxes. Write \(m=\sum_{\ell=1}^S m_\ell\).
If the law has an atom at zero, setting all \(m\) crossing bonds to zero suffices, since then \(A=0\).
This costs at most a constant times \(2^S L^{d-1}\) in negative log probability.

\medskip\noindent\emph{A single map for all levels.}
Suppose \eqref{eq:density} holds. Apply \eqref{eq:map} to all \(m\) bonds at once with \(t=a/(2\beta)\).
For independent standard normal \(G_e\) and their common distribution function \(\Phi\), use inputs
\[
 Y_e=u_\ell(2\Phi(G_e)-1),\qquad e\in E_\ell,\qquad
 u_\ell=u_*\,2^{-(d+1)(S-\ell)/2},\quad
 u_*=\min\{a/2,\sqrt{t/2^{2d}}\}.
\]
These inputs are independent uniforms on \([-u_\ell,u_\ell]\) with derivatives bounded by \(u_\ell\).
Let \(\nu\) now denote the law of \(j=T^{-1}(Y)\). Since \(|\partial_e F|\le\beta\), every \(|j_e|\le a\).

Let \(W_\ell\) consist of \(\sigma_i\sigma_j/N\) for pairs first separated at level \(\ell\), and write \(M_\ell(y)=\av{W_\ell}_{T^{-1}(y)}\).
Condition on all \(G_e\) at levels strictly greater than \(\ell\).
Each level-\(\ell\) box is a union of final boxes. When we flip them together, the two sign changes on each edge joining them cancel.
The resulting flip of the level-\(\ell\) box changes the signs of inputs only at levels up to \(\ell\), since every later cut is internal to a level-\(\ell\) box.
Thus each component of \(M_\ell(Y)\) still has conditional mean zero by the same symmetry as before. Crucially, this argument fixes the later \emph{inputs}. The inverse map may change bonds at all levels.

Apply Gaussian Poincar\'e to the remaining coordinates. Their input derivatives are bounded by \(u_\ell\) since the widths increase with the level.
Dropping columns can only decrease the squared Hilbert--Schmidt norm in \eqref{eq:grad}. After averaging we get
\[
 \E\norm{M_\ell(Y)}^2\le
 \frac{u_\ell^2}{4t}(b_{\ell-1}-b_\ell).
\]
The pairs are counted exactly once across the levels. Using \(b_{\ell-1}\le 2^{d(2-\ell)}\) gives
\[
 \E_\nu A\le\sum_{\ell=1}^S\frac{u_\ell^2}{4t} b_{\ell-1}
 \le\frac{2^{-dS}}4\sum_{\ell=1}^S 2^{-(S-\ell)}
 \le q/4 .
\]
Together with \eqref{eq:counts}, this shows \(\nu\{\chi\le s\}\ge1/2\).

\medskip\noindent\emph{Cost in the original law.}
Let \(U\) be the product uniform law on \([-a,a]^m\).
By the Jacobian bound used in \eqref{eq:jac},
\[
 \frac{d\nu}{dU}\le (1+t\beta^2)^m
     \prod_{\ell=1}^S (a/u_\ell)^{m_\ell}
 \le \exp(C\,2^S L^{d-1}).
\]
Indeed, the logarithm is bounded by \(C\sum_\ell m_\ell(1+S-\ell)\), and \(\sum_{k\ge0}2^{-k}(1+k)=4\).
For one coordinate the uniform law is absolutely continuous with respect to \(\pi\), and its density relative to \(\pi\) has \((1+\alpha)\)-moment
\[
 K=(2a)^{-1-\alpha}\int_{-a}^a p(x)^{-\alpha}\,dx .
\]
Here we set that density to zero on a Lebesgue-null set carrying any singular part of \(\pi\).
By H\"older's inequality, for every event \(H\),
\[
 U(H)\le K^{m/(1+\alpha)}\pi^{\otimes m}(H)^{\alpha/(1+\alpha)} .
\]
Taking \(H=\{\chi\le s\}\) and using \(2^S\le4(2/q)^{1/d}\) proves \eqref{eq:surface}, since \(q^{-1/d}L^{d-1}=N s^{-1/d}\).
\end{proof}

\begin{remark}[A discrete obstruction]
Symmetry of the bond law alone cannot suffice over the whole range of thresholds.
On a ring with bonds \(J_e=\pm1\), put \(u=\tanh\beta\) and \(P=\prod_e J_e\). The correlation across edge \(e\) equals
\[
 J_e\frac{u+P u^{L-1}}{1+P u^L}.
\]
Indeed, expanding the edge factors as \(\cosh\beta(1+uJ_e\sigma_i\sigma_j)\) leaves only the empty and full cycle in the denominator and the edge and its complementary path in the numerator.
If \(u>1/\sqrt{2}\), every squared edge correlation exceeds \(1/2\) for large \(L\), regardless of the signs.
The diagonal and both orientations of the edges already give \(\chi>2\).
\end{remark}

\section{How small can the susceptibility be?}\label{sec:floor}

The preceding construction can leave strongly correlated spins in each box. As \(\chi\) approaches one, even correlations between neighbors must be small on average.
We now prove Theorem~\ref{th:floor}.
The first-order relation between couplings and correlations also appears in the inverse Ising expansion of Sessak and Monasson \cite[Appendix~A.1]{SM}.
What we need here is a way to recover that relation at most sites from one bound on a sum of squares.

Write
\[
 \tau=\delta^{1/4},\qquad r^2=\frac{\delta N}{2\beta^2},
 \qquad B_m=f(0)^m v_m r^m .
\]
Constants below may depend on \(D,\kappa,\beta\) and the fixed bond law.
We take \(\delta\) sufficiently small, independently of the graph.

\subsection{Most of the bonds must be weak}

Assume \(\chi\le1+\delta\), so \(\sum_{i\ne j}c_{ij}^2\le\delta N\).
Call site \(i\) good if the sum of \(c_{xy}^2\) over ordered distinct pairs in its closed neighborhood (the site and all its neighbors) is at most \(\tau^2\).
Each pair belongs to at most \(D+1\) such neighborhoods, so there are at most \((D+1)\tau^2N\) bad sites.

At a good site define
\[
 h_i=\beta\sum_{j\sim i}J_{ij}\sigma_j,\qquad
 H_i^2=\beta^2\sum_{j\sim i}J_{ij}^2.
\]
The correlation matrix of the neighbors is within \(\tau\) of the identity in Hilbert--Schmidt norm. Consequently \(\Jav{h_i^2}\ge(1-\tau)H_i^2\).
Pointwise, \(|h_i|\le\sqrt D H_i\).
Concavity of \(\tanh\) on the positive half-line bounds it below by its chord from zero to \(\sqrt D H_i\). For \(H_i>0\) this gives
\begin{equation}\label{eq:chord}
 (1-\tau)H_i\frac{\tanh(\sqrt D H_i)}{\sqrt D}
 \le\Jav{h_i\tanh h_i}
 =\Jav{h_i\sigma_i}
 \le H_i\left(\sum_{j\sim i}c_{ij}^2\right)^{1/2}.
\end{equation}
The equality uses the conditional mean of one spin given the others.
The last factor is at most \(\tau\). Thus \(H_i\le C\tau\) by monotonicity and local invertibility of \(\tanh\).
Using \(\tanh x=x+O(x^3)\) in \eqref{eq:chord} now gives
\[
 H_i^2\le(1+C\tau)\sum_{j\sim i}c_{ij}^2,
\]
also true if \(H_i=0\).
Summing over good sites counts every edge with two good endpoints twice. The bonds on these edges therefore satisfy
\[
 |J_e|\le C\tau,\qquad
 \sum_{e\text{ with two good endpoints}} J_e^2\le(1+C\tau)r^2.
\]

For each possible set of bad sites, ignore the \(k\le C\tau^2 N\) edges touching that set.
The probability of the required restrictions on the remaining edges is at most
\[
 \left(\sup_{|x|\le C\tau} f(x)\right)^{m-k}
      v_{m-k}\,r^{m-k}(1+C\tau)^{(m-k)/2}.
\]
This is an unconditional bound for each prescribed set, so we can sum it over all choices.
To compare with \(B_m\), note that \(v_{m-k}/v_m\le(C\sqrt m)^k\).
Indeed, slicing the unit ball in dimension \(n\) at first coordinates of absolute value at most \(1/(2\sqrt n)\) gives \(v_n\ge c\,v_{n-1}/\sqrt n\).
Since \(m\le DN/2\), division by \(B_m\) gives an upper bound
\[
 \exp\bigl(o(N)+CN\tau\bigr)(C/\sqrt\delta)^k .
\]
The \(o(N)\) comes only from the density supremum and can be dropped for the standard Gaussian.
There are at most \(\exp(C N\tau^2\log(1/\tau))\) possible sets. To see this, weight each subset of size \(h\) by \(\tau^{2h}\), sum to get \((1+\tau^2)^N\), and divide by the smallest allowed weight.
Both the number of sets and the deleted coordinates therefore cost \(O(N\tau^2\log(1/\tau))\) in the logarithm. This proves the required upper bound.

\subsection{Enough of the ball suffices}

For the lower bound, restrict the bonds to
\begin{equation}\label{eq:restricted}
 \max_e|J_e|\le\tau,\qquad \norm J\le r'=(1-D\beta\tau)r .
\end{equation}
Let \(K_{ij}=\beta|J_{ij}|\) on edges and zero otherwise. This symmetric matrix has operator norm bounded by its largest row sum, at most \(D\beta\tau<1\).
We use a special case of the Dobrushin comparison principle \cite[Corollary~2.6]{RvH},
\begin{equation}\label{eq:walks}
 |c_{ij}|\le\sum_{n\ge1}(K^n)_{ij}\quad(i\ne j).
\end{equation}

Here is a direct argument. Pin spin \(j\) to opposite signs in two copies. In both copies choose the same uniformly random unpinned site and resample it from its conditional law using the same uniform random number.
Take a stationary distribution of the finite joint chain. Its marginals are the pinned Gibbs laws by irreducibility of the individual chains.
If \(p_i\) denotes the disagreement probability, then \(p_j=1\) and
\(p_i\le\sum_k K_{ik}p_k\) for \(i\ne j\).
Indeed, at an update the chance of disagreement is the difference in the conditional probabilities of a plus spin in absolute value. Since these probabilities are \((1+\tanh h_i)/2\), this is at most the sum of \(K_{ik}\) over disagreeing neighbors. Stationarity cancels the probability of leaving site \(i\) untouched.
Spin reversal makes \(|c_{ij}|\) half the absolute difference between the two pinned means at \(i\), hence at most \(p_i\). Iterating \(p\le e_j+Kp\), with \(e_j\) the \(j\)-th unit vector, gives \eqref{eq:walks}.

It follows that
\[
 \left(\sum_{i\ne j} c_{ij}^2\right)^{1/2}
 \le\sum_{n\ge1}\norm{K^n}_{\HS}
 \le\frac{\norm K_{\HS}}{1-D\beta\tau}
 =\frac{\sqrt2\,\beta\norm J}{1-D\beta\tau}
 \le\sqrt{\delta N}.
\]
Thus \eqref{eq:restricted} implies \(\chi\le1+\delta\).

It remains to check how much volume the coordinate restriction removes.
If \(r'\le\tau\) the whole ball qualifies. Otherwise \(m\ge\kappa N\) and \(r'>\tau\) give \(m\ge c/\tau^2\).
For a standard Gaussian vector \(Z\in\R^m\) the direction \(Z/\norm Z\) is uniform. The entire radial segment in this direction qualifies whenever
\[
 \norm Z\ge\sqrt m/2,\qquad
 \max_e|Z_e|\le \frac{\tau\sqrt m}{2r'} .
\]
The threshold on the right is at least \(c/\tau\).
By independence and the one-coordinate Gaussian tail bound, the second event has probability at least \(\exp(-Cm\exp(-c_2/\tau^2))\).
The first event fails with probability at most \(e^{-c_1m}\) by exponential Markov applied to \(e^{-\norm Z^2}\).
The qualifying volume fraction is therefore at least
\[
 \exp\bigl(-Cm\exp(-c_2/\tau^2)\bigr)-e^{-c_1m}
 \ \ge\ \exp(-C'm\tau).
\]
For the last inequality factor out the first exponential. For small \(\tau\) the remaining factor is at least \(1-e^{-c_1m/2}\), and \(m\ge c/\tau^2\).

The radius reduction costs \(O(m\tau)\) in log volume. Integrating the density using its infimum on \([-\tau,\tau]\) costs a further \(o(m)\) compared with \(f(0)^m\), or \(O(m\tau^2)\) for Gaussian bonds.
This proves the lower bound and completes the proof of Theorem~\ref{th:floor}. \hfill\(\square\)

The uniformity in \eqref{eq:floor} is on the logarithmic scale per vertex.
For a fixed graph this also gives a probability ratio tending to one. On growing graphs the ratio can be sensitive to errors much smaller than order \(N\) in the logarithm.

\section*{AI assistance}
AI tools contributed to proof development, literature searches, drafting and informal verification. Separate AI agents checked the arguments. These checks do not constitute peer review or formal verification.

\end{document}